\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,hmargin=1.09in,vmargin=.94in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,71,98}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={P. B. Kronheimer},
  pdftitle={Nonvanishing of Khovanov skein lasagna modules of Stein surfaces}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Kh}{\operatorname{Kh}}
\newcommand{\Lee}{\operatorname{Lee}}
\newcommand{\tb}{\operatorname{tb}}
\newcommand{\TB}{\operatorname{TB}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\cD}{\mathcal D}
\newcommand{\cS}{\mathcal S}
\newcommand{\bb}{\mathbf b}
\newcommand{\uu}{\mathbf u}
\newcommand{\vv}{\mathbf v}
\newcommand{\dd}{\mathbf d}
\newcommand{\tpose}{^{\mathsf t}}
\newcommand{\perf}{\operatorname{Perf}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\subp}{^{>0}}
\newcommand{\quotp}{^{\leq 0}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\kk}{\mathbf k}
\newcommand{\cW}{\mathcal W}
\newcommand{\Cl}{\operatorname{cl}}
\newcommand{\HH}{\operatorname{HH}}
\newcommand{\KhR}{\operatorname{KhR}}
\newcommand{\ch}{\operatorname{Ch}}
\newcommand{\bF}{\mathbf F}
\newcommand{\bG}{\mathbf G}
\newcommand{\bn}{\mathbf n}
\newcommand{\bm}{\mathbf m}
\newcommand{\bP}{\mathbf P}
\newcommand{\bQ}{\mathbf Q}
\newcommand{\br}{\mathbf r}
\newcommand{\bs}{\mathbf s}
\newcommand{\barc}{\operatorname{Bar}}
\newcommand{\sL}{\mathcal S^{\mathrm{Lee}}_0}
\newcommand{\ann}{\mathcal A}
\newcommand{\Frob}{\mathsf{x}}
\newcommand{\wk}{\widehat{\mathcal W}}
\newcommand{\raw}{\mathcal T}
\makeatletter
\def\ps@headings{\ps@plain
  \def\@evenhead{\normalfont\footnotesize\thepage\hfil
  \textsc{Khovanov skein lasagna modules}\hfil\hbox to 1em{}}
  \def\@oddhead{\normalfont\footnotesize\hbox to 1em{}\hfil
  \textsc{Nonvanishing for Stein surfaces}\hfil\thepage}
  \def\@oddfoot{}\def\@evenfoot{}}
\makeatother
\title[Lasagna modules of Stein surfaces]{Nonvanishing of Khovanov skein lasagna modules\\
of Stein surfaces}
\author{P. B. Kronheimer}
\date{24 December 2026 \enspace$\cdot$\enspace Manuscript for review}
\begin{document}
\begin{abstract}
We prove that the empty filling is nonzero in the rational
Khovanov skein lasagna module of a compact Stein surface.
The lasagna $s$-invariant vanishes in class zero and is at least
two in every nonzero class. This gives the Stein nonvanishing
assertion of Ren and Willis. We give applications to
diffeomorphisms and minimal genus in connected sums of Stein
surfaces.
\end{abstract}
\maketitle

\section{Introduction}

Let $X$ be a compact connected Stein domain of real dimension
four, with its complex orientation. We use the rational
$\mathfrak{gl}_2$ skein lasagna module of Morrison, Walker and
Wedrich \cite{MWW} and the increasing Lee filtration of Ren
and Willis \cite{RW}. Our first result concerns the cost of
representing the canonical Lee classes by fillings.

\begin{thm}\label{main}
The empty filling represents a nonzero element of
$\cS^2_{0,0,0}(X;0;\Q)$. For the lasagna $s$-invariant one has
\[
             s(X;0)=0,\qquad
             s(X;\alpha)\ge 2\quad
             \text{if }0\ne\alpha\in H_2(X;\Z).
\]
\end{thm}

To the author's knowledge, this gives the first examples of
compact four-manifolds with $b_2^+>0$ having finite lasagna
$s$-invariants, a possibility raised explicitly in
\cite[\S6.12]{RW}. The examples can be taken to be simply
connected and to have arbitrarily large $b_2^+$. Indeed,
the boundary connected sum of $n$ copies of the Gompf nucleus
$N(2)$ is simply connected and has $b_2^+=n$.

Theorem~\ref{main} proves the general Stein assertion of
\cite[Conj.~6.19]{RW}. There is a more precise question in
that conjecture. If $X_f(K)$ is the trace of surgery on a knot
$K\subset S^3$ with framing $f$ below its maximal
Thurston--Bennequin number $t$, is $s(X_f(K);1)=s(K)-f$?
We obtain
\[
            t+1-f\ \le\ s(X_f(K);1)\ \le\ s(K)-f.
\]
In particular the formula follows when $s(K)=t+1$.
We leave the equality for general $K$ open.

The main point is a uniform estimate for cables. Suppose
temporarily that the Stein handle presentation has no
one-handles. A two-handle is attached along a Legendrian knot
with framing one below the contact framing. Take $u$ parallels
in the surgery framing. In the cable formula of Ren and Willis
one subtracts $u$ from the filtration degree. Adding oppositely
oriented pairs makes $u$ arbitrarily large even in homology
class zero. A support estimate for the cable must recover
this entire linear term.

We keep the contact framing on the outside and put a single
negative full twist, including the individual framing turns,
inside the solid torus. This gives a map of filtered complexes
from the surgery cable to a simpler object. Two different
properties of the map enter the argument.
\begin{enumerate}
\item The target is built from direct summands of the contact
parallels. On these, Ng's strong Khovanov bound \cite{Ng}
accounts for the full Thurston--Bennequin number. The shifts
of the summands recover the linear term $u$.
\item The map detects the individual Lee generators. We test
this on the zero-framed unknot, using Ren's calculation of
the $s$-invariants of $T(u,u)$ with all orientations \cite{R}.
A splitting in the annular Lee category transports the test to
an arbitrary exterior. In particular one can distinguish a
nonzero vector of signed multiplicities from its negative.
\end{enumerate}
The distinction in the last sentence is what improves the
bound from zero to two. In class zero the two vectors of
multiplicities coincide.

We give a chain construction of the required placement.
It is closely related to the derived horizontal trace of
Gorsky, Hogancamp and Wedrich \cite{GHW} and to the gluing
and diagonal arguments in \cite{G,E}. Our application requires
a calculation over the polynomial ring interpolating between
ordinary and Lee homology. We prove the particular gluing
statement used here directly. The essential observation is
that the relevant mapping complexes for a fixed \emph{open}
braid have cohomology concentrated in degree zero. This lets
us use the tangle movie theorem in the homotopy category and
still perform the final closure on complexes.

There is a second result. For the Lee module write $h$ for
cohomological degree and $q(z)$ for increasing filtration
degree, with the normalizations of \cite{RW}.
\begin{thm}\label{all}
At any fixed total homology class and height $h$, every
nonzero $z\in\sL(X;\Q)$ satisfies
\[
                              h+q(z)\ge 0 .
\]
This also holds with a Legendrian boundary link in its
contact framing.
\end{thm}
This assertion includes linear combinations of the canonical
generators. The extra argument compares the relations between
orientation words of the same signed multiplicities. As an
application, if a nonzero class $F$ is represented by a
square-zero torus, then for every $\ell\in\Z$ the ordinary
module in class $\ell F$ has infinite rank in each of the
bidegrees $(0,0)$ and $(0,2)$. The independent fillings are
parallel copies of the torus, with at most one dot in all.

\subsection*{Minimal genus and diffeomorphisms of connected sums}
When a smooth four-manifold is given as a connected sum, one
can ask whether every diffeomorphism must respect the resulting
decomposition of its second homology, up to permutation.
Applications to questions of this sort formed part of the
motivation for this work. We begin with a bound on the least
genus $g_Y(\alpha)$ of a smooth, closed, connected, oriented
surface embedded in $Y$ and representing $\alpha$.

\begin{cor}\label{connected-genus}
Let $Y$ be a connected sum or a boundary connected sum of
compact connected Stein surfaces $X_1,\ldots,X_n$. Write
$\alpha\in H_2(Y;\Z)$ as $\sum_i\alpha_i$, with
$\alpha_i\in H_2(X_i;\Z)$. Then
\[
       2g_Y(\alpha)\ \ge\ \alpha^2+2\,\#\{i:\alpha_i\ne 0\}.
\]
If $\alpha\ne 0$ and each nonzero $\alpha_i$ is represented
in $X_i$ by a connected surface $\Sigma_i$ with
$2g(\Sigma_i)=\alpha_i^2+2$, then the internal connected sum
of these surfaces realizes the minimum genus in $Y$.
\end{cor}
\begin{proof}
By the genus bound and additivity of Ren and Willis
\cite[Cor.~4.16 and Thm.~4.11(4)]{RW} and Theorem~\ref{main},
\[
  2g_Y(\alpha)-\alpha^2
    \ \ge\ s(Y;\alpha)
    \ =\ \sum_i s(X_i;\alpha_i)
    \ \ge\ 2\,\#\{i:\alpha_i\ne 0\}.
\]
Only the individual summands need be Stein. Joining the
$\Sigma_i$ by tubes gives a representative of $\alpha$ of genus
$\sum_{\alpha_i\ne 0}g(\Sigma_i)$. This attains the bound
since $\alpha^2=\sum_i\alpha_i^2$.
\end{proof}

In particular, every smoothly embedded sphere in $Y$ representing
a nonzero class has square at most $-2$. Thus $Y$ cannot have
$S^2\times S^2$ as a smooth connected summand, since either
factor sphere would give a nonzero class of square zero.

For example, take copies $N_i$ of the Gompf nucleus $N(2)$
of an elliptic $K3$ surface. Each admits a Stein structure
(Section~\ref{nuc}). The fiber torus $F_i$ has square zero
and meets the section once. For arbitrary integers $m_i$ we have
\[
       g_Y\Bigl(\sum_i m_i F_i\Bigr)=\#\{i:m_i\ne 0\}.
\]
Indeed, identify $F_i$ with $S^1\times S^1$. For $0<\epsilon<1$
the map $(u,v)\mapsto (u^{m_i},v,\epsilon u)$ embeds a torus
in $F_i\times D^2$ representing $m_i F_i$. Apply
Corollary~\ref{connected-genus} to the tori with $m_i\ne 0$,
taking a sphere in a ball for the zero class. In particular,
the internal connected sum of the $n$ fibers has minimum genus
$n$ in the class $F_1+\cdots+F_n$.

\begin{cor}\label{nucleus-sums}
Let $Y$ be the connected sum or the boundary connected sum of
$n\ge 1$ copies $N_i$ of the Gompf nucleus $N(2)$. Every
diffeomorphism of $Y$ preserves orientation and permutes the
summands in the orthogonal decomposition
\[
       H_2(Y;\Z)=L_1\oplus\cdots\oplus L_n,\qquad
       L_i=H_2(N_i;\Z).
\]
\end{cor}
\begin{proof}
The fiber torus $F_i$ and the section sphere $S_i$ give a
basis of $L_i$, with
\[
       F_i^2=0,\qquad S_i^2=-2,\qquad F_i\cdot S_i=1.
\]
An orientation-reversing diffeomorphism would take $S_i$ to
a sphere of square $2$, contrary to Corollary~\ref{connected-genus}.
For any diffeomorphism $f$, the surfaces $f(F_i)$ and $f(S_i)$
therefore both satisfy $2g(\Sigma)-[\Sigma]^2=2$. By the same
corollary, each of their classes has just one nonzero component.
Since the two classes have intersection number one, these
components belong to the same summand $L_j$. Their intersection
matrix has determinant $-1$, so they form an integral basis
of $L_j$. Thus $f_*L_i=L_j$, giving the required permutation.
\end{proof}

In the basis $F_i,F_i+S_i$ each $L_i$ is the integral
hyperbolic plane $H$. Thus the corollary gives
\[
   \operatorname{im}\bigl(\operatorname{Diff}(Y)
           \longrightarrow O(H^{\oplus n})\bigr)
         \ \subseteq\ O(H)^n\rtimes\mathfrak S_n .
\]

\subsection*{Organization}
Sections~\ref{cable}--\ref{consequences} give the proof of
Theorem~\ref{main} using the annular construction. The
construction and the proof of its placement property occupy
Sections~\ref{app}--\ref{place}. Section~\ref{whole} proves
Theorem~\ref{all}. Section~\ref{nuc} gives the torus application
and an exact calculation for the cables of a Stein nucleus.

\subsection*{Acknowledgements}
The author used ChatGPT, an AI system developed by OpenAI,
at every stage of this work. In response to the author's
questions and suggestions, ChatGPT obtained the results of
this paper and worked out
their proofs, including the construction of the annular
quotient and the argument for placing it in the surgery
diagram. ChatGPT also drafted and revised the entire manuscript.

This work was supported by a Simons Foundation grant
[\#14760-09, P.B.K.] through the Simons Collaboration on New
Structures in Low-Dimensional Topology. The author thanks the
Simons Foundation for arranging access to ChatGPT and OpenAI
for providing it through the \emph{ChatGPT for Academic
Researchers} program.

Finally, the author thanks Qiuyu Ren for comments on a first
version of this paper.

\section{Fillings, cables and grading conventions}\label{cable}

\subsection*{The two skein modules}
We recall the features of \cite{MWW,RW} that we use.
A filling with boundary a framed oriented link $L\subset
\partial X$ consists of a framed oriented surface in $X$ with
finitely many interior balls removed, together with a vector
in the framed link homology of the input link on each of
their boundary spheres. The outer boundary is $L$. One imposes
multilinearity, isotopy and the local relation that evaluates
a filling inside a ball by the link cobordism map. A dot
denotes the local action of the degree-two generator of the
Frobenius algebra. We take $L=\varnothing$ unless indicated.

For ordinary homology write $\cS^2_{0,h,q}(X;\alpha;\Q)$
for the summand of height $h$, quantum grading $q$ and surface
class $\alpha$. In Lee theory the surface class and height
are still gradings. A filling with surface $\Sigma$ and input
vectors $v_i$ has height $\sum_i h(v_i)$ and filtration cost
\[
                          -\chi(\Sigma)+\sum_i w(v_i),
\]
where $w$ is the increasing framed quantum filtration at a
link. A dot costs two. The subspace of filtration at most
$j$ is spanned by fillings of cost at most $j$. The degree
$q(z)$ is the infimum of such $j$ for $z$ and can a priori
be $-\infty$. Quantum degree modulo four is still a grading.

For $L=\varnothing$, the canonical Lee basis of
\cite[Thm.~4.1]{RW} is indexed by pairs
$(\alpha_+,\alpha_-)$ of integral two-classes. Its element
$x_{\alpha_+,\alpha_-}$ has total class $\alpha_++\alpha_-$
and height $-2\alpha_+\cdot\alpha_-$. It is represented, up
to a nonzero normalization, by coloring the two parts of a
representative surface by the two Lee idempotents. In particular
\[
             s(X;\alpha)=q(x_{\alpha,0}),\qquad
             x_{0,0}=[\varnothing]_{\Lee}.
\]
For a boundary link one uses the corresponding relative
classes and a partition of its components. We use the
gluing rule of \cite[Thm.~4.9]{RW} for these generators.

\subsection*{The trace of a surgery link}
Now suppose $X$ is obtained from a ball by attaching only
two-handles. We call such an $X$ a \emph{trace}. We distinguish
this use of trace in four dimensions from the horizontal
trace of a category below.
Let the attaching link be $J=J_1\cup\cdots\cup J_m$, with framing
matrix $M$ and $f_i=M_{ii}$. Use the handle basis for $H_2(X;\Z)$.
Write $C_{\uu}$ for the cable of the framed link with $u_i$ copies
in packet $i$, and $N=\sum_i u_i$. An orientation $o$ specifies a
signed count $b_i$ in each packet, the number following $J_i$ minus
the number going backwards. Here and below a \emph{packet} is the set of parallel copies of
one component. An orientation word records the directions of
all these copies. Write $x_o$ for the individual Lee
generator belonging to this word. The sign of a copy is
relative to a chosen direction of the attaching circle.

At the cable stage with reference directions summing to
$\alpha_i$ on each component, the map into the module in class
$\alpha$ caps the link by parallel handle cores. It preserves
height and shifts the filtration by $-N$. Indeed there are
$N$ core disks. The filtered presentation
\cite[(15), (28)]{RW} says that these maps give the quotient
filtration as the numbers of extra pairs vary. More explicitly,
after averaging over the permutation groups in the packets,
the module is the filtered colimit of the cable homologies
with this shift. A transition adds an opposite pair by a
once-dotted annulus and averages. The same presentation with
gradings holds in the ordinary theory over $\Q$.

For a link we write $w$ for the increasing framed quantum filtration of Ren--Willis.
For a vector $x\ne0$, $w(x)$ is the smallest level containing it.
Write $h$ for cohomological degree. With reference orientations
alternating in each packet, set $d_i=u_i\bmod 2\in\{0,1\}$ and
$W=\dd\tpose M\dd$. Then \cite[Prop.~2.8]{RW}
\begin{equation}\label{height}
 h(x_o)=\tfrac12(\bb\tpose M\bb-W).
\end{equation}
At this height measure degree by
\[
                 \lambda(x)=h+w(x)-N .
\]
We use the following conversion throughout. If $(H,J')$
are ordinary classical Khovanov degrees of a link in $S^3$,
then the classical degrees on the mirror are
$(-H,-J')$ by duality. For the original link with its chosen
framing and reference orientation of total writhe $W$, the
framed theory uses
\[
             (h,w)=(-H,J'-W).
\]
Indeed for classical mirror degrees $(i,j)$ the rule is
$(h,w)=(i,-j-W)$ by \cite[(9)]{RW}. Total writhe includes
the self-framings and twice the pairwise linking numbers.
Changing the reference by a writhe difference $\Delta W$
changes $(h,w)$ by $(-\Delta W/2,\Delta W/2)$
\cite[(10)]{RW}. The identification carries the Lee line of
an absolute orientation to the line for the same orientation,
as one also sees from \cite[Rem.~B.3]{RW}.

For $N>0$ let $s_{\rm cl}(\overline{C_{\uu}},o)$ be the
classical link $s$-invariant on the mirror with the indicated
orientation. Then
\begin{equation}\label{value}
       \lambda(x_o)=1-s_{\rm cl}(\overline{C_{\uu}},o)
                            -\bb\tpose M\bb-N .
\end{equation}
Indeed when the reference is $o$ this follows from (13) of
\cite{RW}. Changing the reference back adds $h$ to height and
subtracts $h$ from framed weight. The empty cable has value zero.
For a fixed $\bb$, \cite[Prop.~5.4]{RW} gives
\begin{equation}\label{inf}
 s(X;\bb)=\inf_{r_i\ge0}\lambda(x_o),\qquad
              u_i=|b_i|+2r_i,\quad r_i\in\Z.
\end{equation}
At a given width any word with the prescribed counts gives the
same value, since the parallel points can be permuted by an
isotopy. The values are nonincreasing as one adds pairs, as in
the proof of the cited proposition. Indeed the undotted and
dotted annular births give two independent combinations of
the two extensions by opposite directions. The dot has
eigenvalues $1,-1$ on them. Thus either extension costs at
most two more than the old word, exactly compensated by the
width correction. This explains the infimum in place of a
limit. One reason to vary the counts at a \emph{fixed} width
is that the words $o$ and $-o$ have the same height. It will be
important to control their sum and their difference.

\subsection*{The loss in applying the contact bound to the surgery cable}
Suppose $f_i=\tb(J_i)-1$. Stabilize each Legendrian attaching
circle once, making its contact framing $f_i$. Its Reeb translates
now give the surgery cable itself. The total Thurston--Bennequin
number in the coherent orientation is $\uu\tpose M\uu$.
Consequently Ng's inequality gives $h+w\ge0$ on ordinary homology
by the same grading conversion as in Section~\ref{contactsec}.
It passes to Lee homology. For $N>0$ the sum and difference of
the two opposite generators have different residues modulo four.
Their degrees differ by at least two and $x_o$ has the larger
degree, as explained below. This gives
\[
                   \lambda(x_o)\ge 2-N .
\]
In particular the first opposite pair in class zero has value
exactly zero, since the values are nonincreasing from the empty
cable. This check needs no annular gluing. It also shows why the
direct application of Ng's theorem loses control at large width.

\subsection*{Annular complexes and placement}

For the tangle argument take $\kk=\mathbb C$ and
$A=\kk[T]$, with $w(T)=4$ and dot $\Frob$ satisfying
$\Frob^2=T$. The ordinary fiber is $T=0$. The Lee fiber is $T=1$,
where weight gives a filtration and a grading modulo four. We use $E_v$ for $v$
product-framed, alternating cores of a solid torus. Their reference
winding is $d=v\bmod 2$. We work separately with $d=0,1$. The filtration of a rational
Lee vector and all rational rank inequalities can be tested after
extending scalars to $\kk$. This follows from exactness of scalar
extension on the filtration subspaces and their quotients. In
particular we may use complex coefficients for the equivariant
movie theorem without a descent assertion about individual maps.

Here is the precise role of the annular category. In winding
$d$ use rectangles whose lower and upper edges carry
alternating signs starting with $+$, with lengths congruent
to $d$ modulo two. A planar matching from a word to itself
gives an object upon annular closure. One works with the
horizontal trace of these matching categories, retaining
the Hochschild chains in the morphisms. Section~\ref{app}
defines this dg category $\raw_d$. Let $\ann_d$ denote its
perfect hull, in the homotopy category. Thus we can take
shifts, finite cones and direct summands. The object $E_v$
is obtained by closing a row of $v$ identity strands. Planar
complexes, in particular crossing complexes, enter by closing
their matrices. Throughout, the bidegree of a morphism class
means cohomological degree in the mapping complex and
internal weight. We reserve $[1]$ for cochain suspension,
which lowers generator height by one.

\begin{prop}[Placement in a fixed exterior]\label{hyp}
Fix disjoint parametrized framed solid tori in $S^3$, with
a winding $d_i\in\{0,1\}$ for each. There is an $A$-multilinear
operation
\[
    \Phi:\ann_{d_1}\times\cdots\times\ann_{d_m}
                \longrightarrow\perf^{\rm gr}(A)
\]
exact separately and commuting with shifts. It can be chosen
for one braid presentation of the exterior, with the following
properties.
\begin{enumerate}
\item On annular closures of disk tangles cut at the indicated
alternating words it gives the equivariant complex of the placed link.
This includes the powers and the framed full twists. The
comparison intertwines marked strand dots.
\item The construction specializes at $T=0,1$. The specialized
operations agree with base change on objects and arrows from
$A$, and are defined on the full perfect hulls in the fibers,
including their new summands. At $1$ a dot idempotent selects
the corresponding Lee color of the placed component.
\end{enumerate}
\end{prop}

We do not require a functor for varying embeddings or a comparison
of two braid presentations. We do require placement of the
\emph{maps} obtained after cancellations in the annular category.
A pair of separate calculations of link homologies at $0$ and $1$
would lose this information.

Here is the filtration consequence. The target consists of perfect
complexes of graded $A$-modules. We can use bounded graded free
models, since finitely generated graded projectives over $\kk[T]$
are graded free. An arrow of bidegree zero is then represented
by a homogeneous chain map. On a bounded graded free model
over $A$, filter the $T=1$ complex by the weights of its generators.
An entry $cT^k$ of a weight-zero map lowers generator weight by $4k$.
The map is filtered and its associated graded is the $T=0$ map.
This applies to homotopies too. In particular this
filtration is independent, up to filtered homotopy equivalence,
of the graded free model. At a fixed height,
either an upper or a lower bound for the ordinary support passes
to the Lee filtration by the finite spectral sequence. We shall
use both directions, on different objects.

\section{The quotient of a full twist}\label{sortsec}

Write $P_u$ for the negative full twist on $u$ cores, with one
negative framing turn per strand. We put $P_0=E_0$. In the classical
mirror we resolve the positive braid
$(\sigma_1\cdots\sigma_{u-1})^u$. Use raw classical shifts $(p,q)$,
in which a through choice contributes $(0,0)$, a turn $(1,1)$,
and a split trivial circle $(0,\pm1)$. Put
\[
                           e=q-p .
\]
The letter $q$ here is a shift in the classical mirror, distinct
from the increasing filtration $w$.

We recall two facts about the calculation in one annulus.
The first is the diagonal bound of \cite[Prop.~7.2]{E}.
We prove the required statement over $A$ in the matching
model in Section~\ref{powers}. Put $\delta=h+w$.
For every nonzero class in $\Hom^{h,w}(E_v,E_{v'})$ we have
\begin{equation}\label{diag}
       h\le0,\qquad \delta\ge0,\qquad
                   \delta=0\ \Longrightarrow\ (h,w)=(0,0).
\end{equation}
The weight-zero part in height zero is the
Temperley--Lieb category at loop value two. Write $S_v$ for
its simple of highest weight $v$, the top summand of $E_v$.
In precise terms, we split the idempotents of this ordinary
semisimple category inside $\ann_d$. Thus the diagonal
estimate also holds between these summands and their
bidegree-$(0,0)$ morphisms are scalars for equal labels and
zero for distinct labels.

For the second fact it is convenient to use the centered degrees
\[
           h_c=h+W/2,\qquad w_c=w-W/2 .
\]
Their sum is $\delta$. Changing the reference orientation leaves
the centered degrees unchanged. For the zero-framed unknotted placement the
original framed writhe of the pattern is $-d^2$.
A resolution factor with raw shifts $(p,q)$ contributes
\begin{equation}\label{shift}
 h_c=p-u^2/2,\qquad w_c=u^2/2+u-q,\qquad
                  \delta=u-e .
\end{equation}
Indeed there are $u(u-1)$ classical braid crossings, of which
$(u^2-d^2)/2$ are negative in the alternating reference. Subtract
this number from the raw height, and add the number of positive
crossings minus twice the number of negative ones to the raw
quantum shift. Finally use $w=-j-W$ for classical mirror grading
$j$. The framing turns are included in $W$. In particular
the actual shifts relative to the unshifted power are
\[
              h=p-\tfrac12(u^2-d^2),\qquad
              w=\tfrac12(u^2-d^2)+u-q .
\]
These are shifts of the pattern in the annular category.
For an exterior of framing $t$ the unshifted packet has
writhe $td^2$ and the twisted packet has writhe $(t-1)d^2$.
The difference is still $-d^2$. With several packets all
cross terms in the writhe are unchanged, because the signed
reference windings are fixed.

\begin{lem}\label{tower}
There is a finite filtration by triangles of $P_u$ with shifted
simple factors $S_v$ as in \eqref{shift}, satisfying
\begin{equation}\label{loss}
                  D=(u^2-v^2)/2-p\ \ge0 .
\end{equation}
It can be arranged to give one exact triangle
\[
          P_u\subp\longrightarrow P_u
            \xrightarrow{\ \pi_u\ }P_u\quotp
            \longrightarrow P_u\subp[1]
\]
in which the left term has only factors with $e>0$ and the
right term only factors with $e\le0$.
\end{lem}
\begin{proof}
For the height assertion resolve from the right and straighten the
remaining prefix as soon as a turn is taken. More explicitly, at width $k$ the braid to resolve is a
prefix of $(\sigma_1\cdots\sigma_{k-1})^k$, or the flipped
presentation. A nonempty prefix can be written with $m<k$
complete rows followed by $i$ letters, $1\le i\le k-1$.
By the annular isotopy of \cite[Lemma~A.3(1)--(3)]{RW}
(see also \cite[Lemma~B.0.3]{T}), turning the last letter gives
a prefix at width $l<k$ of the same parity, possibly flipped,
with possibly a split local unknot. Read a flipped prefix
from the other end. These annular isotopies can be used in
the horizontal trace by the cut calculation of
Section~\ref{app}.

Here is a counting proof of the estimate for the number
$\omega$ of negative crossings of the turned prefix in the
orientation induced by the smaller coherent braid. Record the
directions on the $k$ strands at the initial cut. Their signed
sum has absolute value $l$ by annular winding. Restore the
turned crossing and complete the original full twist, carrying
these signs along the strands. Every pair crosses twice, so
the full twist has
\[
          2\,\frac{k+l}{2}\,\frac{k-l}{2}=\frac{k^2-l^2}{2}
\]
opposite-sign crossings. These include the $\omega$ negative crossings
of the prefix and the restored crossing, since the turn joins
opposite directions. If $m<k-1$ there is at least one further
complete row. Its first strand crosses every other strand and
both signs are present. Hence
\[
        1+\omega\le(k^2-l^2)/2,
        \quad\text{strictly if }m<k-1 .
\]
The raw height
increment is $1+\omega$, one for the turn and $\omega$ for undoing
the normalization of the turned prefix. Indeed a diagram of
length $L$ with $\omega$ negative crossings has classical
normalizing shifts $(-\omega,L-3\omega)$. Comparing with a
smaller positive diagram of length $L'$ thus adds
$(\omega,L'-L+3\omega)$ to the raw shifts, apart from the
turn and any local circle. Through choices cost zero
in raw height. The bounds telescope. Decomposing the last power
into simple summands can only decrease its width. This proves
\eqref{loss}. No estimate of the quantum shift in a turn is needed.

More precisely, a filtration here is a finite tower of triangles
$A_{j+1}\to A_j\to B_j\to A_{j+1}[1]$, starting at $A_0=P_u$
and ending at zero, with $B_j$ a shifted simple. Such a tower
is supplied by the successive crossing triangles above.
Order the factors from quotient to subobject. An attaching map
for successive shifts $(p,q),(p',q')$ has underlying bidegree
\[
           (1+p-p',\,q'-q),\qquad\delta=1+e'-e .
\]
If $e>e'$, \eqref{diag} forces the map to vanish or to have
underlying bidegree $(0,0)$. A nonzero map in the latter case
identifies identical simples, so the two-step subquotient is
zero and we delete the pair. If the map is zero the two-step
subquotient splits and we may exchange the factors. More
explicitly, the octahedral axiom for
$A_{j+2}\to A_{j+1}\to A_j$ gives a triangle with middle term
the cone of $A_{j+2}\to A_j$ and connecting arrow
$B_j\to B_{j+1}[1]$. In the split case, composing $A_j$ with
the projection of this cone to $B_{j+1}$ and taking the fiber
gives the new intermediate term. Every operation
decreases the length or the number of inversions. Cutting the
resulting list at zero gives the triangle. The map $\pi_u$ has
degree zero. The cut is unique up to isomorphism over $P_u$.
In fact from any factor with $e>0$ to one with $e'\le0$ a map
of height $j\le0$ and weight zero has underlying
$\delta=j+e'-e<0$. The same vanishing holds on their extensions,
so the triangle axiom and the long exact Hom sequence give a
unique comparison on quotient terms in both directions.
\end{proof}

\section{One test for all the signed counts}\label{testsec}

Place $P_u$ on a zero-framed unknot. Its classical mirror is
$T(u,u)$. For an orientation with $p_+$ positive and $p_-$ negative
strands let $a=p_+-p_-$, so $p_++p_-=u$. The height is
$h=(d^2-a^2)/2$. For $u>0$, Ren's formula \cite[Thm.~1.1]{R}
reads
\[
 s_{\rm cl}(T(u,u);a)
       =(|a|-1)^2-2\min(p_+,p_-)
       =a^2-|a|+1-u .
\]
By \eqref{value} with framing $-1$ the corresponding Lee vector
has
\begin{equation}\label{exact}
                 \lambda(x_o)=1-s_{\rm cl}+a^2-u=|a| .
\end{equation}

What could come from $P_u\subp$ at that height? The closure
of $E_v$ is a zero-framed unlink. Its ordinary height is zero
and its weights are at most $v$. Thus every ordinary factor on
the omitted side satisfies
\[
       h=(d^2-v^2)/2-D,\qquad \lambda\le v-e .
\]
Matching heights forces $v^2+2D=a^2$. In particular $v\le |a|$,
and $e>0$ gives
\begin{equation}\label{strict}
                    \lambda\le v-e<|a|.
\end{equation}
The same strict bound holds for the entire omitted object in
ordinary homology by the long exact sequences, then in Lee homology
by the filtration argument. Its image cannot contain $x_o$.
Exactness at $P_u$ gives $\pi_u(x_o)\ne0$ in this placement.
The case $u=0$ uses the identity.

\smallskip
For example, at width four one has the following tests on the
\emph{same} map. The last column is only an upper bound.
\begin{center}
\begin{tabular}{@{}crrcc@{}}
\toprule
$a$ & $h$ & $\lambda(x_o)$ & possible $v$ by height &
 $\lambda$ on the omitted side\\
\midrule
$0$ & $0$ & $0$ & $0$ & $\le-1$\\
$\pm2$ & $-2$ & $2$ & $0,2$ & $\le1$\\
$\pm4$ & $-8$ & $4$ & $0,2,4$ & $\le3$\\
\bottomrule
\end{tabular}
\end{center}
The six balanced words are individually detected. We will see in Section~\ref{whole} that all six images
span just one line.

\subsection*{Why a test on the unknot suffices}

Nonvanishing after one placement gives a nonzero annular morphism.
A further argument is needed to keep it nonzero after a different
placement. This argument takes place entirely at $T=1$, with the
filtration temporarily forgotten.

\begin{lem}\label{split}
Choose at most one word for each signed count in a packet.
On the sum of the corresponding Lee summands of $P_u$,
the restriction of $\pi_u$ has a left inverse in the unfiltered
annular Lee category.
\end{lem}
\begin{proof}
Write $e_\pm=(1\pm\Frob)/2$. For reference signs $\sigma_j$ and
colors $\epsilon_j=\pm1$, the count is
$\sum_j \sigma_j\epsilon_j$ in the oriented foam convention
of \cite[Appendix~B]{RW}. In particular the sign of a color
is interpreted relative to the reference strand.

Between two colored powers, bend one row of endpoints over.
The boundary signs now alternate and bending has reversed the
signs on one side. Each arc has opposite signs and equal colors
at its ends. This forces equality of the two signed counts.
Conversely, if the counts agree, each color occurs equally often
at positive and negative ends. Remove an adjacent pair of equal
colors, and repeat. If no such pair exists in a nonempty list,
the colors alternate, contradicting the balance. Thus there is a
noncrossing matching.

For fixed boundary colors the compatible matchings form one
matrix block in the Lee matching algebra. Indeed the colored
Hom for any pair of them is a line, and the surgery
multiplications along compatible colors are nonzero. Equivalently, each compatible colored matching has
endomorphism ring $\kk$ and any two are isomorphic, since
composing a basis cobordism with its reflection gives a
nonzero scalar. The actions of the two power idempotents on
the Hochschild chains select precisely this boundary block.
Indeed they whisker the coefficient by the boundary dots,
which form central projectors in the matching algebra. After
delooping, the algebra is a finite product of matrix algebras.
The Hochschild homology of the selected block is therefore
a single line in height zero. The opposite Hom
lines compose nontrivially by reflecting a colored matching.
Each closed colored circle in this composition contributes the
class of a one-dimensional summand. Consequently the category
generated by colored powers, cones and summands is a direct sum
of categories of perfect $\kk$-complexes, indexed by counts.

There is a useful shortcut for the twisted packet. Before closing,
the full twist is an invertible \emph{pure braid}. Sliding the
dot idempotents through it returns them to the same endpoints.
In the disk category on a fixed color word the identity matching
is a simple generator of the corresponding matrix block.
The colored braid is an invertible complex in that block, hence
a height shift of the colored identity. This last assertion also
follows by expanding a complex as a sum of shifted copies of
the identity and multiplying by its inverse. Closing gives a
shifted simple in the indicated count. No change of solid-torus
chart is needed.

By \eqref{exact}--\eqref{strict} the morphism on each such
simple is nonzero. A nonzero map from a shifted simple in this
semisimple derived category splits. Here we need only the
subcategory generated by powers. Its description follows
directly from the preceding Hom calculation, since cones of
matrices between shifted simples reduce by row and column
operations to sums of cones of identities and zero maps. The splitting for a given
count kills all other selected counts because the cross Homs
vanish. Taking their sum proves the assertion.
\end{proof}

For a link take the product of the $\pi_{u_i}$ in the given
exterior. The restriction to the span of one word per count
\emph{vector}
is injective on Lee homology. To see this even when some component
counts repeat, choose a word and apply its componentwise left
inverses. Every other selected word is killed in at least one
packet. The original word maps to itself. Only the forward map
needs to be filtered.

\section{The contact calculation}\label{contactsec}

Now give the exterior tubes the framings $f_i+1$. The placed
full twists recover the original surgery cable. Let $B$ be the
joint placement of the quotients $P_{u_i}\quotp$, and denote the
induced degree-zero filtered map by
\[
                          \Pi:C_{\uu}\longrightarrow B ,
\]
using the link as shorthand for its complex.
For $\vv=(v_i)$ let $D(\vv)$ be the untwisted parallel link in
these exterior tubes, oriented coherently in each packet. Put
\[
                        c(\vv)=\vv\tpose(M+I)\vv .
\]
Use ordinary classical bidegrees $(H,J')$ on $D(\vv)$ in its
\emph{original} orientation and ambient three-sphere.

\begin{prop}\label{support}
If $\Kh^{H,J'}(D(\vv);\Q)\ne0$ implies $J'-H\ge c(\vv)$
for all widths $0\le v_i\le u_i$ of the indicated parities, then
every nonzero homogeneous vector in a selected span as above has
$\lambda\ge0$.
\end{prop}
\begin{proof}
On a factor of $B$ we may replace each simple by the power of
which it is a summand for purposes of support. The coherently oriented link contributes $\delta=J'-H-c(\vv)$ by mirror duality
and the framed correction. More explicitly, the classical mirror
degrees are $(-H,-J')$ and $w=J'-c(\vv)$. Reorienting the
reference does not change $\delta$. The contribution of the
pattern in packet $i$ to $\delta$ is $u_i-e_i$ by \eqref{shift}.
Consequently the total degree after subtracting $N$ is
\begin{equation}\label{cancellation}
         \boxed{\ \lambda=J'-H-c(\vv)-\sum_i e_i\ } .
\end{equation}
The $e_i$ are nonpositive on the retained factors. Separate exactness of placement gives a finite
tower for $B$ by applying each packet triangle in succession.
The ordinary support of $B$ lies in $\lambda\ge0$ by exactness. Its Lee
filtration satisfies the same bound. The map $\Pi$ is filtered
and injective on the chosen span by Lemma~\ref{split}. This gives
the bound on that span.
\end{proof}

\subsection*{The geometric input}
Suppose $J$ is a simultaneous Legendrian surgery diagram in the
standard contact $S^3$. Write $t_i=\tb(J_i)=f_i+1$.
Take $v_i$ sufficiently small Reeb translates of $J_i$. The Reeb
normal and contact normal are homotopic through nonzero normal
vectors along the knot, so these are precisely the parallels in
framing $t_i$. The translates are Legendrian. Their total
Thurston--Bennequin number is
\begin{align*}
 \tb(D(\vv))
   &=\sum_i \big(v_i+v_i(v_i-1)\big)t_i
                      +2\sum_{i<j}v_i v_j\operatorname{lk}(J_i,J_j)\\
   &=c(\vv).
\end{align*}
The first two terms count the individual knots and the ordered
pairs in one packet. The last term counts pairs in different
packets. Ng's strong inequality \cite[Thm.~1]{Ng} gives precisely
$J'-H\ge\tb(D(\vv))$ in every ordinary bidegree. For the empty
link the assertion holds directly. Thus there is no remaining
height restriction in Proposition~\ref{support}.

\subsection*{Where the extra two comes from}
If $\bb\ne0$, choose $o$ and its \emph{global} reverse $-o$.
They have distinct count vectors $\bb,-\bb$ and equal height.
Their entire two-dimensional span has the lower bound above.
With the normalization of \cite[Prop.~2.8(4)]{RW}, the vectors
\[
                         x_o+x_{-o},\qquad x_o-x_{-o}
\]
belong to the respective quantum residues $-W-N$ and
$-W-N-2$ modulo four. Both
are nonzero. Their $\lambda$-degrees are therefore nonnegative
integers differing by at least two. The filtration splits by
residue, so the degree of $x_o$ is the larger of the two degrees.
This proves $\lambda(x_o)\ge2$. When $\bb=0$ the reverse has the
same count and Lemma~\ref{split} gives no such independence. We still have
$\lambda(x_o)\ge0$, and the empty cable realizes equality.
Taking \eqref{inf} proves both formulas for the trace.

\section{Ordinary fillings and one-handles}\label{consequences}

\subsection*{Comparison for specified fillings}
We record a version of the comparison that keeps track of
representatives. We apply it first to the empty filling and
later to unions of tori.

\begin{lem}\label{ordinary}
Let $Y$ be a trace. Let $\Sigma_1,\ldots,\Sigma_r$ be closed
framed surfaces, possibly dotted or empty, in the same total
class. Suppose
\[
         -\chi(\Sigma_i)+2\,\#\{\text{dots on }\Sigma_i\}=q_0
\]
is independent of $i$. If the images of their Lee classes in
$\gr^{q_0}$ are independent, the ordinary classes of the
same dotted surfaces are independent in quantum degree $q_0$.
\end{lem}
\begin{proof}
This is the chain argument of \cite[proof of Thm.~1.11]{RW}.
Put the surfaces transverse to the cocores with the dots
away from the intersections. After shrinking neighborhoods
of the cocores, the parts inside them are parallel core disks.
We may arrange the framings to be standard there. The
remaining surface lies in the ball with a collar. As a dotted
movie applied to the vacuum, it gives a Lee cycle whose
top part in normalized degree $q_0$ is the ordinary cycle
for that same surface. Indeed one specializes a homogeneous
movie at $1$ and $0$. Removing $N$ disks adds $N$ to the
cost, canceled by the shift at that cable stage.

Move to a common stage and symmetrize. As in the proof of
the cited theorem, the filtered maps for these operations
have the ordinary maps as their top parts. If a nontrivial
linear combination of ordinary fillings vanished, at some
finite later stage its representing cycle would be a boundary
$db$. The corresponding Lee cycle would have the form
$db+c$ with $c$ of lower degree. Subtracting $d_{\Lee}b$
represents the same class strictly below $q_0$. Averaging
the resulting homology class is filtered and fixes the
symmetric image. This contradicts independence in the
associated graded.
\end{proof}

For the Legendrian surgery trace we have
$q([\varnothing]_{\Lee})=s(X;0)=0$. The lemma with $q_0=0$
proves survival of the ordinary empty filling.

\subsection*{Adding cancelling handles}
Use the Stein handlebody theorem
\cite{Gompf}, \cite[Thm.~2.5]{O} to present a compact connected
Stein domain by its zero-, one- and two-handles. In the contact boundary of the
one-handlebody choose a standard set of cancelling attaching
circles, each passing once over its own one-handle. They can
be chosen disjoint from the old attaching link and made
Legendrian by approximation in disjoint neighborhoods. Use
contact framing minus one on these new handles. Attach them
first. Smooth handle cancellation gives a ball. Its
contact boundary is fillable, hence tight, and is contactomorphic
to the standard tight $S^3$ by Eliashberg's uniqueness theorem \cite{Eli}. The old link
remains Legendrian with its prescribed contact surgery coefficients.
Thus the enlarged domain $Y$ is a trace of the kind just treated.
There is no constraint on the smooth framing for the
cancellation, since the attaching circle meets the belt sphere
of the corresponding one-handle geometrically once.

Attaching the extra handles last gives $i:X\hookrightarrow Y$.
The relative handles all have index two, so $H_3(Y,X)=0$ and
$i_*:H_2(X;\Z)\to H_2(Y;\Z)$ is injective. Monotonicity
\cite[Cor.~4.18]{RW} gives
$s(X;\alpha)\ge s(Y;i_*\alpha)$. At zero use also the empty
representative. The ordinary module map takes empty to empty.
This finishes the deduction of Theorem~\ref{main}
from Proposition~\ref{hyp}.

\subsection*{Consequences}
By the parity formula \cite[Thm.~4.11(3)]{RW}, the lower bound
improves to three when $\alpha^2$ is odd. For a trace built from
a ball with two-handles only, \cite[Thm.~1.11]{RW} also gives a
nonzero ordinary class in each integral homology class, since the
corresponding Lee generator has finite filtration.

\begin{cor}\label{legend}
If $L\ne\varnothing$ is an oriented Legendrian link in $\partial X$
with the contact framing and $\alpha$ is a relative class with
boundary $[L]$, then $s(X;L;\alpha)\ge2$.
\end{cor}
\begin{proof}
Carry out Legendrian surgery on $L$, obtaining a larger Stein
domain $Y$. Capping by the core disks $D$ gives $\widehat\alpha$
with nonzero image in $H_2(Y,X)$, one entry $\pm1$ per component.
The relative square of each disk is $-1$, the difference between
the handle framing and the incoming contact framing. Thus
$\chi(D)+[D]^2=0$. By \cite[Cor.~4.14]{RW},
\[
 2\le s(Y;\widehat\alpha)
   \le s(X;L;\alpha)-\chi(D)-[D]^2=s(X;L;\alpha).
\]
\end{proof}

\subsection*{The generator of a knot trace}
For a knot $K$ put $t=\TB(K)$, the maximum Thurston--Bennequin
number. If $f<t$ we obtain
\[
                  t+1-f\ \le\ s(X_f(K);1)\ \le\ s(K)-f .
\]
Indeed the width-one cable gives the upper bound. For the lower
bound start at framing $t-1$ and blow up $t-1-f$ interior points
on the core disk. A neighborhood of the proper transform with
the original ball gives the trace at framing $f$. Each exceptional
coordinate is $\pm1$ and contributes one by
\cite[Thm.~4.11(4), Cor.~4.18, Ex.~6.1]{RW}. This proves the
generator formula conjectured in \cite{RW} when $s(K)=t+1$.
The two bounds can differ in general.

\section{The trace of the planar matching categories}\label{app}

We now construct the categories used in the first part of the
proof. They are needed only for the two windings $0,1$. We give
the chain model so that the two specializations, and especially
the comparison before and after closing a braid, can be checked
without an assertion about higher functoriality of link movies.

\subsection*{Planar conventions}
Use the equivariant $\mathfrak{gl}_2$ foam calculus with
elementary symmetric parameters $\mathsf e_1=0$, $\mathsf e_2=-T$ and the framed convention of
\cite[(2.2)--(2.3), Thm.~2.4]{MWW}. In particular the movie conventions
of \cite{ETW} are used with crossings switched, as prescribed
immediately after \cite[(2.3)]{MWW}. To fix the shifts without
ambiguity, for cooriented strands a positive crossing has the
thick resolution of weight shift $+1$ in height $-1$ mapping
to the through resolution at $(0,0)$. A negative crossing
has the through resolution at $(0,0)$ mapping to the thick
resolution of weight shift $-1$ in height one. Here a thick
resolution has two trivalent vertices joined by a 2-edge. A
negative framing turn adds one to the weight. The blue
Frobenius algebra has $\Frob^2=T$, $\epsilon(1)=0$,
$\epsilon(\Frob)=1$. The dot has
weight two. A circle has generator weights $-1,1$. We number
cohomological shifts by the heights of the generators, use
differential of degree $(1,0)$, and use only height for Koszul
signs. With this choice the classical comparison uses the
mirror, with $w=-j-W$, as in \cite[(9)--(10)]{RW}.

Fix $d\in\{0,1\}$. Write $n$ for the alternating signed word
of length $n\equiv d\bmod 2$ starting with $+$, allowing the empty
word. Let $\cD(n,m)$ be the graded $A$-linear category of blue
planar matchings from $n$ to $m$, allowing circles, with planar
foam maps. All its arrows are in cohomological degree zero.
Composition of rows is denoted $GF$, with $F$ first. The signs
alternate on the boundary after bending, so every unoriented
open matching has a unique allowed orientation. For closed circles use the shading convention, or retain the given orientation and deloop. We recall the
specific disk facts being used.
\begin{enumerate}
\item Between two matchings, bending gives the evaluation of
the circles of their closure, up to grading shift. These Homs
are finite free over $A$, with basis obtained by bending back
the disks with zero or one dot. A circle deloops by the two
births and the dual deaths. These assertions also hold for
unions of already oriented planar matchings placed side by side,
even when the combined list of ends is not alternating.
\item At alternating boundary the disk bracket can be computed
by the dotted Bar--Natan bracket. We use the equivalence and
comparison of cubes in \cite[Thms.~A, B, 4.6]{BH}. Specifically, use the standard orientation functor
$E^0$ of \cite[\S4.3, (4.2)]{BH}, choosing the leftmost
region white. This is a 2-functor on the rectangles with
alternating boundary. The shading agrees at a common cut, so
the orientations it assigns to a stack and to its constituent
rows agree. The signs comparing the crossing
differentials are absorbed by the vertex isomorphisms of the
cube. In particular an actual tangle with these ends has a
bounded model on matchings. We use this comparison for objects,
keeping actual maps by transport through the disk equivalence.
We use no projective sign choices to define a slide.
\item Matchings admit left and right adjoints by reflected
matchings with internal shifts. For $F:n\to m$ let $F^R$
denote the right adjoint, so that the unit and counit are
$1_n\to F^R F$ and $F F^R\to1_m$. The shifts make these maps
weight zero. For a cup, for example, the birth has weight
$-1$ and the saddle weight $1$, so the reflected cap is
shifted up by one. We may also use the unshifted rows and
keep the two opposite degrees on the unit and counit.
The shifts cancel in every use of a pair of them below.
\end{enumerate}
Here are details about matching the disk conventions in the
second item. Only blue outer endpoints are required. Before
specializing, take the two parameters of \cite[Def.~2.6]{BH}
to be $\mathsf e_1,-\mathsf e_2$. In rank two the only nontrivial seams are
of type $(1,1,2)$. Cutting the necks of the facets alongside
the seam circles in a closed foam reduces the evaluation to
the two Frobenius traces and the theta foam. In
\cite[Lemma~2.18 and Cor.~2.23]{ETW} the blue trace sends
$1,\Frob$ to $0,1$, the red trace sends $1$ to $-1$, and the
theta pairing on the two blue disks, in cyclic order, is
$\epsilon(p(\Frob)q(\mathsf e_1-\Frob))$ up to the order sign. In the basis
$1,\Frob$ this is alternating with off-diagonal entries $1,-1$,
since $\Frob(\mathsf e_1-\Frob)=\mathsf e_2$. These are the evaluations in
\cite[Ex.~2.12 and Thm.~2.13]{BH}. One can choose the same
seam order throughout. To switch the theta sign, a foam $C$
with source web $V$ is multiplied by
$(-1)^{\chi(C_{\rm red})-\chi(V_{\rm red})}$. This factor is
multiplicative under composition by additivity along the common
web. On closed foams it is the parity sign of the number of
seams, and on purely blue maps it is one.
Thus testing all closures gives the disk relations in the
equivariant evaluation quotient, already before base change.
See also \cite[Appendix~A.2.2, footnote~10]{RS}. For the disk calculation one can equivalently use the
cup bases of \cite[Thm.~2.10, \S4.1]{BH}. The comparison on
closed evaluations gives a map to the evaluation quotient,
and the dual bases remain dual by the neck-cutting relation.
Thus the web isomorphisms and the comparison of the two
cubes apply with these coefficients. We keep track of colors
in the oriented foam model. Forgetting the red facets without
the disk equivalence can conjugate dots.

The shifted objects in adjunction formulas can always be treated
as external grading shifts. The diagram categories can be taken
strict by using strings of rows (the identity is the empty
string). Homs use the stacked diagrams. Comparison films between
subdivisions of a stack are the order-preserving rescalings of
height. Two ways to rescale give isotopic films, since the
reparametrizations interpolate through increasing ones.
In disjoint slots do this independently, with collars of the
ends. This gives strict concatenation and interchange on
strings. In particular one does not quotient by arbitrary
motions permuting identical closed circles.

\subsection*{A bar description}
We spell out the variant of the horizontal trace of
\cite[\S6, especially Def.~6.16]{GHW} used here. For a
degree-zero graded category $\cD$ and a coefficient
$U:\cD^{\op}\otimes\cD\to\ch(A)$, use the normalized
Hochschild chains $\barc_{\cD} U$. A term has a string
\[
        F^0\xrightarrow{f_1}F^1\longrightarrow\cdots
              \xrightarrow{f_r}F^r
     \quad\text{and}\quad x\in U(F^r,F^0).
\]
This denotes a tensor product of the coefficient with the $r$
arrow spaces, summed over objects and divided by degeneracies.
All tensors are over $A$. Internal weight is additive. If $x$
has height $p$, total height is $p-r$, and the differential is
$d_U+(-1)^p b$. The zeroth face of $b$ acts by $f_1$ in the
second argument, the last by $f_r$ in the first, and internal
faces compose consecutive letters. Use alternating signs.

For a single annulus, the objects are planar endomorphism rows
$P:n\to n$, written $\langle P\rangle_n$. For $Q:m\to m$ take
\begin{equation}\label{simplebar}
 \Hom(\langle P\rangle_n,\langle Q\rangle_m)
  =\barc_{\cD(n,m)} U_{P,Q},\qquad
 U_{P,Q}(G,F)=\Hom(GP,QF).
\end{equation}
In particular the length-zero part contains the planar maps,
using the intervening row $1_n$. Write $\raw_d$ for this
\emph{uncompleted} dg trace. Its perfect hull in the homotopy
category is $\ann_d$. The passage to the hull first adds shifts
and finite twisted complexes and then takes the idempotent
completion of the homotopy category. A finite twisted complex
is a finite direct sum of shifted objects with a strictly triangular
matrix of degree-one maps satisfying the differential equation
$dD+D^2=0$. In particular a bounded planar complex enters
by its matrix of length-zero maps. This procedure preserves
homotopies and cones.

We need two variations. First, label $k$ positions with parities
and let $\rho$ be a permutation preserving those parities. For
$\bn=(n_a)$ write $(\rho\bn)_a=n_{\rho(a)}$. A trace object is
now a tuple $\bP=(P_a:n_a\to n_{\rho(a)})$. From this to
$\bQ=(Q_a:m_a\to m_{\rho(a)})$ take an independent bar in
each variable $F_a\in\cD(n_a,m_a)$ with coefficient
\begin{equation}\label{twisted}
        U_{\bP,\bQ}(\bG,\bF)=
        \bigotimes_{a=1}^k\Hom(G_{\rho(a)} P_a,Q_a F_a).
\end{equation}
Denote the resulting dg category by $\raw_\rho$. At the identity
permutation this is just the tensor product of the individual
traces. A letter in slot $a$ acts at its two ends on the slots
$a$ and $\rho^{-1}(a)$ in \eqref{twisted}. Always order
the coefficient first and the bars in increasing slot order.
Thus the sign of $b_a$ is $(-1)^{p+\sum_{i<a}r_i}$ for lengths
$\br=(r_i)$.

Second, we can use coefficients given by maps of complexes
between planar stacks with prescribed tangles, as in
\eqref{mixed} below. In either case the rule for composition
is the following. For successive arrows with strings $\bF,\bG$
and coefficients $x,y$ of heights $p,q$ the new coefficient is
\begin{equation}\label{paste}
              (y\bF^0)\circ((\rho\bG^{\bs})x)
\end{equation}
in \eqref{twisted}. Here $\bG^\bs$ consists of the terminal
objects of the individual strings. For ordinary untwisted
actions replace $\rho\bG^\bs$ by the left action of $\bG^\bs$.
In slot $a$ take the signed sum of grid paths from $(0,0)$
to $(s_a,r_a)$ through $G_a^i F_a^j$, one step in one index
at a time. The sign in each slot is the shuffle signature
relative to the $G$ steps followed by the $F$ steps. Multiply
by the Koszul sign
\[
                  (-1)^{p|\bs|+\sum_{i<j} r_i s_j},
            \qquad |\bs|=\sum_i s_i .
\]
This moves $x$ past the outer bars and groups the two bars
in each slot together.

For clarity, two paths differing by the order of a horizontal
and a vertical step give opposite contributions on the face
that combines those steps, since the corresponding square
commutes by interchange. The other interior faces give exactly
the internal faces of the two input strings. The end faces
agree with the actions on \eqref{paste}. This proves the chain
rule, with the internal differential using the usual rule for
composition. The construction respects degeneracies.
Associativity follows since both orders give all three-way
shuffles once with the same signs and the same pasted coefficient.
Identities have length zero and identity intervening rows.
This verifies the dg structure also in the presence of a
nonzero internal differential.

\subsection*{Moving a cut}\label{seam}
Here is why annular diagram simplification applies in the
one-slot model. For $F:n\to m$, $G:m\to n$ the cyclic arrow
\[
    c(F,G):\langle GF\rangle_n\longrightarrow\langle FG\rangle_m
\]
has intervening row $F$ and coefficient $1_{FGF}$. Put
$U=F^L$ and write $\eta:1_m\to FU$, $\epsilon:UF\to1_n$.
An inverse uses the row $U$ and coefficient
$b=(G\eta)(\epsilon G)$. Indeed $bF=(G\eta F)(\epsilon GF)$
is identified with $(GF\epsilon)(G\eta F)=1$ by the length-one
bar relation with letter $\epsilon$. In the other direction
$Fb=(FG\eta)(F\epsilon G)$ is identified using $\eta$ with
$(F\epsilon G)(\eta FG)=1$. The overall grading shifts on $U$
cancel. These formulas work for a bounded complex $G$ by using
diagonal matrices.

Moving the cut past a crossing requires a little more. For an
arrow $f:F\to F'$ the square of the two cyclic arrows has
difference
\[
          c(F',G)\,(Gf)-(fG)\,c(F,G).
\]
This is the boundary of the one-letter string $f$ with coefficient
$1_{F'GF}$, as a map from $\langle GF\rangle$ to
$\langle F'G\rangle$. For a complex $G$ the diagonal one-letter
homotopy has degree $-1$. It passes a matrix differential with
a minus sign, so the terms involving that differential cancel.
For example, a homotopy-commuting square
$bf-f'a=dH+Hd$ gives the map of cones with diagonal entries
$b,a[1]$ and off-diagonal entry $H$ in the convention
$d_{\operatorname{Cone}(f)}=\left(\begin{smallmatrix}
d&f\\0&-d\end{smallmatrix}\right)$. It is an isomorphism in
the homotopy category if $a,b$ are. Using the signed
interchange of the two complex directions, this gives the
cyclic isomorphism for a two-term crossing complex. A complex on the other side of the cut can
therefore be kept intact. Cups, caps and crossings generate the
successive seam moves. Use the raw unoriented
Bar--Natan cube for these moves. Applying $E^0$ at a cut
chooses the standard signs on its feet independently of the
orientations of the original diagram there. For example the
directions reached halfway through an oriented braid need not
alternate. At the initial cut the disk comparison identifies
this model, with its overall shifts, with the oriented bracket.
At an intermediate cut only the standardly oriented resolutions
and their saddle maps are used. The shifts in comparing a
turned prefix with its straightening are restored using the
classical normalizations on the two complete diagrams as in
Lemma~\ref{tower}. This suffices
to move the seam off each Reidemeister disk and apply the planar
bracket equivalence in the proof of Lemma~\ref{tower}. We need
existence of the isomorphisms, with no independence of the path
of the seam. In particular an annular flat resolution can be
straightened to ordered cores with local circles. Delooping the
local circles then gives exactly the shifts of powers used in
Section~\ref{sortsec}.

\section{The diagonal and the permutation cycles}\label{powers}

\subsection*{The unshifted powers}
Put $E_n=\langle 1_n\rangle_n$. In \eqref{simplebar} the
coefficient between two powers is the diagonal bimodule.
We may compute its Hochschild homology on one circle-free
representative per planar matching. Indeed every row is a sum
of shifts of these by delooping. The restriction is the usual
additive Morita equivalence. Concretely, resolving the diagonal
on these representatives by the two-sided Yoneda bar gives a
resolution on the larger category too, since evaluation on any
pair of rows reduces by direct sums and shifts to evaluation on
representatives. This restriction precedes the following estimate
on bar letters.

For $2s=n+m$ feet the resulting algebra is the equivariant
matching algebra. Between matchings with $c$ circles in their
bent closure the least weight is $s-c$. In weight zero there
are just the identity lines. Normalize relative to the matching
idempotents. Every bar letter has weight at least one, so
$h=-r$ and $w\ge r$ at length $r$. We give details of the
strict assertion on the diagonal, following the argument in
\cite[Prop.~7.2(1)]{E}.

At $T=0$ the algebra is the all-cup corner of the positively
graded extended arc algebra $C=K_s^s$ of Brundan and Stroppel
\cite[(6.7)--(6.8), Cor.~5.4]{BS}. Indeed at alternating boundary the
oriented cup basis agrees with the ordinary arc basis
\cite[\S6.2, after Cor.~6.3]{BH}. The product is the
ordinary blue surgery product, with $\Frob^2=0$. The algebra $C$
is split quasihereditary. Here is one justification that its
positive Hochschild homology vanishes. At a step of a heredity
chain the ideal $I=CeC$ is projective on the left, $eCe$ is
semisimple and $I\simeq Ce\otimes_{eCe}eC$. For the last
isomorphism, multiplication is surjective with kernel killed by
$e$ on the left. It splits on the left, so this kernel is a
summand of a sum of copies of $Ce$ and hence zero. It follows
that $I$ is projective as a bimodule over our field. Also
$\bar C=C/I$ satisfies $\bar C\otimes_C^{\mathbb L}\bar C
\simeq\bar C$ by the length-one projective resolution and
$I^2=I$. Thus
\[
 \HH_j(C)\hookrightarrow\HH_j(C,\bar C)
                 \simeq\HH_j(\bar C)\quad (j>0).
\]
The isomorphism follows by inducing the diagonal resolution to
$\bar C$ on both sides. Induction proves the assertion.

At positive weight $w=r$ there is no chain of length $r+1$.
Consequently in the extended algebra there is \emph{no cycle}
at length $r$ and weight $r$. Use normalized Hochschild chains relative to
the subalgebra spanned by the vertex idempotents. This computes
the usual Hochschild homology, since this subalgebra is separable.
The corner chains inject as a subcomplex, including the cyclic
coefficient. Indeed they use just the sequences of vertices in
the corner and the same positive-weight arrow spaces between
them. This is all that is needed from the inclusion.
The same absence of cycles holds over $A$, since reduction
modulo $T$ is injective on the chain groups at the minimal
weight $r$. This proves \eqref{diag}.

At $(0,0)$ the class of each matching identity is one basis
vector and multiplication is stacking. A split circle contributes
two by the length-one relations for the two summands of the
delooping. This is the Temperley--Lieb calculus at circle value
two. In characteristic zero it splits into the simple labels
$S_v$ of Section~\ref{sortsec}, with
\begin{equation}\label{tldec}
 E_n\simeq\bigoplus_{j=0}^{\lfloor n/2\rfloor}
 S_{n-2j}^{\oplus\left(\binom nj-\binom n{j-1}\right)}.
\end{equation}
Here and below the tensor calculus at a fixed winding can
equivalently be read using alternating copies of the defining
two-dimensional representation and its dual. Formula
\eqref{tldec} is the ordinary tensor power decomposition.
All these maps are homogeneous maps of the required bidegree
before specialization. At $T=1$ we can calculate the entire
bar using the colored matrix blocks of Lemma~\ref{split}.

\subsection*{One trace per component}
Consider a cycle of $\rho$ with at least two positions. Name
two consecutive rows $P_1,P_2$ and use $F_2$ for the intervening
bar variable. The labels here are in cycle order. Integrate out
$F_2$ by killing all terms of positive length in this variable
and by pasting the two coefficients at length zero. For example,
suppressing the initial and terminal indices on the other variables,
the map is
\begin{align*}
\barc_{F_2}\big(
 \Hom(F_2 P_1,Q_1 F_1)&\otimes \Hom(F_3 P_2,Q_2 F_2)\big)\\
 &\longrightarrow\Hom(F_3 P_2P_1,Q_2 Q_1 F_1).
\end{align*}
The two occurrences of $F_2$ are the two arguments of the
coefficient. In a two-cycle $F_3$ refers to the remaining
slot $F_1$, with its appropriate end index.

This is a quasi-isomorphism. The two modules in that variable
are the representables
\[
     \Hom(F_2,Q_1 F_1 P_1^L),\qquad
     \Hom(Q_2^L F_3 P_2,F_2).
\]
For the first, insert the unit of $P_1^L\dashv P_1$
on the right and then apply the given map. For the second,
apply $Q_2^L$ on the left and use its counit. Thus the chains
in the $F_2$ variable are a two-sided Yoneda bar between
representables (with their grading shifts). Its augmentation
is a homotopy equivalence, with contraction obtained by
inserting the identity of the representing object at one end.
Undoing the adjunctions, the triangle identities identify this
augmentation with pasting.
The comparison is natural in all the other variables, so
filtering by their total length gives the same conclusion for
the multibar. The map is a dg functor. In fact, the length-one
boundary in the removed variable vanishes by interchange,
and the shuffle product adds the lengths in that variable.
When both lengths are zero, interchange again identifies the
two pastings. Retain the original order of the other bars.
Any final reordering into cycle order uses the Koszul sign
$(-1)^{r_i r_j}$ per inverted pair. No diagonal on a repeated
variable is involved.

Contracting around each cycle gives a quasi-equivalence
\begin{equation}\label{contract}
         \raw_\rho \longrightarrow
             \bigotimes_{c\in\operatorname{cyc}(\rho)}\raw_{d_c}
\end{equation}
where $d_c$ is the parity on cycle $c$.
This is a statement about the dg categories before completion. For essential
surjectivity put the chosen row in one position of the cycle
and identities elsewhere. On planar maps with identity
intervening rows this choice lifts the maps strictly as well.
For instance, on a cycle with rows $P_1,P_2,P_3$ and
successive variables $F_1,F_2,F_3$, first remove $F_2$, obtaining
the row $P_2P_1$, then remove $F_3$, obtaining $P_3P_2P_1$
with the single bar in $F_1$.
It is important to use separate bar lengths until this
contraction is finished.

\section{Equivariant placement for a fixed braid}\label{place}

We prove Proposition~\ref{hyp}. For a fixed braid $\beta$ with
permutation $\rho$ we will construct a span of dg functors
\[
  \bigotimes_{c\in\operatorname{cyc}(\rho)}\raw_{d_c}
  \ \xleftarrow{\ \sim\ }\ \wk_\beta\
  \longrightarrow\ \ch(A).
\]
The left-hand arrow is a quasi-equivalence. We use two
descriptions of the coefficients of $\wk_\beta$. The map to
the left uses their cohomology, on which the tangle movie
theorem gives identities. The map to the right uses actual
complexes. The bridge between them is good truncation in the
\emph{coefficient} degree.

\subsection*{Open braid coefficients}
Present the cores of the exterior solid tori
as the closure of a braid $\beta$ on $k$ strands. By Markov stabilization of either sign on
individual components we can prescribe the blackboard
self-writhes, hence the exterior framings. To stabilize on a
chosen component, first conjugate so that a strand of that
component is at the outside. Conjugation does not change the
self-writhes and the stabilization changes just the selected
one by one unit. We only use this as
a diagram of the framed link. The Legendrian representative
is needed separately for the estimate on ordinary support.

Let $\rho(a)$ be the exit position of strand $a$.
A packet travels from entrance $a$ to exit
$\rho(a)$, so its assigned length is $n_{\rho(a)}$.
Write $S$ for juxtaposition in position order. Given a word at
each exit, the cabled braid is a complex
\[
           B_{\bn}:S(\rho\bn)\longrightarrow S(\bn)
\]
in the disk foam calculus. Its strands in each packet are
parallel along the specified ribbon, with alternating signs.
It has an inverse up to homotopy given by the inverse braid.
For $\bP:\bn\to\rho\bn$ put $U_P=B_{\bn}S(\bP)$, an open
endomorphism of $S(\bn)$.

Define $\cW$ with the same object labels as $\raw_\rho$. Use
the same independent bars on \emph{matching rows}, replacing
\eqref{twisted} by the complex
\begin{equation}\label{mixed}
   W_{P,Q}(\bG,\bF)=
    \underline{\Hom}_{\rm disk}\big(S(\bG)U_P,\ U_Q S(\bF)\big).
\end{equation}
The underline means the complex of all maps of graded complexes,
with its commutator differential, before passing to homotopy.
At this point $\cW$ uses the entire coefficient complex.
The left action in \eqref{paste} is now $S(\bG^\bs)$ and
the right action is $S(\bF^0)$. Both are by planar rows.
For example one pastes
\[
 S(\bG^\bs)S(\bF^\br)U_P
 \longrightarrow S(\bG^\bs)U_Q S(\bF^0)
 \longrightarrow U_R S(\bG^0)S(\bF^0).
\]
One can retain the two strings of rows on either side of the
fixed braid as formal strings, with the rescalings specified in
Section~\ref{app}. This makes all the actions in the bar
formulas strictly associative. The change of convention between
ordering a juxtaposition by slots or by rows uses the
interchange isomorphism for total complexes. The intervening
matching rows have height zero.

\begin{lem}[Slides on matchings]\label{slides}
For every tuple $\bF:\bn\to\bm$ of actual matching rows there
is a weight-zero homotopy equivalence class
\[
  s_{\bF}:S(\bF) B_{\bn}\ \xrightarrow{\ \simeq\ }\
                         B_{\bm}S(\rho\bF).
\]
It is natural on the full graded matching categories, including
rows with circles, and satisfies in the homotopy category
\begin{equation}\label{stack}
   s_{\bG\bF}=(s_{\bG}\,S(\rho\bF))(S(\bG)\,s_{\bF}),
                      \qquad s_{\mathbf 1}=1 .
\end{equation}
\end{lem}

\begin{proof}
Use the oriented tangle movie theorem of
\cite[Def.~4.1, Thm.~4.5]{ETW}, with the local equivariant
version and framing normalization in
\cite[(2.3) and Thm.~2.4]{MWW}. Use the actual movie sliding
each matching box through its ribbon. The crossings have the
ordering of the fixed braid, with the prescribed crossing
reorderings in the movie category. For the framed shifts observe
that a crossing of two packets of parities $d_i,d_j$ contributes
its sign times $d_i d_j$ to the writhe. This is unchanged
when moving the boxes. The comparison is made over the
universal parameters and then specialized on complexes. Thus
homotopy classes and their identities give homogeneous homotopy
classes and identities over $A$.

For naturality, the box may contain a movie between two planar
matchings. Performing the movie in a box and then sliding it,
or first sliding and then performing the transported movie, are
isotopic cobordisms relative to the ends. Explicitly, trivialize
the disjoint tube of each braid strand by its ribbon. Within
these product coordinates the height of the box can vary
continuously from the exit to the entrance. Varying the time
of the box movie during this translation interpolates between
the two orders, relative to the outside ends. For a vertical
stack, move the successive boxes without changing their order
along the tube. Moving the stack as one or moving the boxes
successively are isotopic by interpolating their ordered
positions, shortening boxes first if needed. This supplies
\eqref{stack}. Cylinders at the identity give the unit.
The planar composition assertion in the movie theorem identifies
the movie of the composite with the pasted maps with precisely
the prescribed end identifications.

It remains to check that these are enough naturality tests.
Bending two blue matchings gives a collection of blue circles.
The disk basis in Section~\ref{app} uses only orientable blue
cobordisms and their dots. These maps are spanned by genuine
oriented movies. In fact the undotted Morse maps are the blue
foam maps, and the handle operator at $\mathsf e_1=0$ is
$m\Delta=2\Frob$ in the normalization $\epsilon(\Frob)=1$. Thus we can
also use half a handle for a dot. The assertion includes the
inclusions and projections for every extra circle in an
intermediate stack. We can transport a handle by the same
isotopy of the box. This proves naturality on all the arrows
required in the bars. In particular it proves transport of an
oriented dot along a strand of an actual braid. It uses functoriality on actual tangles
and never a braiding on arbitrary complexes of webs.
\end{proof}

\subsection*{The truncation step}
The point of \eqref{mixed} is that the following computation
can be made \emph{before} closure.
\begin{lem}\label{truncation}
All the coefficient complexes $W_{P,Q}(\bG,\bF)$ have
cohomology finite free over $A$ concentrated in height zero.
Define
$\wk_\beta$ by replacing each coefficient by its good
truncation in nonpositive degrees, and $\cW_0$ by replacing it
by its zeroth cohomology. There are dg quasi-equivalences
\begin{equation}\label{span}
            \cW\ \longleftarrow\ \wk_\beta\
                        \longrightarrow\ \cW_0 .
\end{equation}
They remain quasi-equivalences after specializing at $0$ or $1$.
\end{lem}
\begin{proof}
Slide $S(\bG)$ through $B_{\bn}$ by Lemma~\ref{slides}. Source
and target now have a common outside $B_{\bm}$. Cancel this
braid in computing the mapping complex. In detail, stacking
an invertible complex induces a homotopy equivalence on mapping
complexes, by stacking its inverse and using the homotopy
equivalences of their composites to identities. It remains
to take maps between
\[
          S((\rho\bG)\bP)\qquad\text{and}\qquad S(\bQ\bF).
\]
These are planar stacks. Bending gives the free height-zero
calculation, with no condition on how adjacent slots meet.

For a coefficient complex $W$ set
\[
 (\tau_{\le0}W)^j=
 \begin{cases}
 W^j&j<0,\\
 \ker(d:W^0\to W^1)&j=0,\\
 0&j>0.
 \end{cases}
\]
The two maps to $W$ and $H^0W$ respect both actions and every
pasting. Indeed nonpositive heights add under pasting and
the degree-zero cycles are closed under these operations.
A degree-zero boundary times a degree-zero cycle is a boundary.
Thus the right arrow discards negative \emph{coefficient}
degrees and passes to classes in coefficient degree zero.
It retains all bar lengths.
Both arrows of \eqref{span} are strict dg functors. We truncate only the
\emph{coefficient}, before adding the negative bar degrees.
The arrow letters in the bar are free. Filtering by total length,
the comparison on each successive quotient is a direct sum of
tensor products of a coefficient quasi-isomorphism with free
arrow spaces, with shifts. One may use the unnormalized bar for
this argument and then divide by the contractible degeneracies.
Induction over finite lengths and exact filtered union give
quasi-isomorphisms of the full Homs. The object labels coincide.

For the scalar extensions, one can use the homotopy equivalence
of each coefficient complex to the free height-zero complex just
computed. It is preserved after tensoring. More explicitly,
every cycle off height zero is a boundary. At height zero the
quotient by boundaries is free. The comparison with the good
truncation can be made on a split complex. Indeed a homotopy equivalence
to free cohomology splits it into this summand and a contractible
complex. The contractible summand splits degreewise into pairs
on which the differential is the identity. This also shows that
good truncation and cohomology commute here with the two base
changes. The same length argument proves the assertion on bars.
\end{proof}

\subsection*{Entering in degree zero}
We claim that there is an isomorphism of dg categories
\begin{equation}\label{entry}
                         \raw_\rho\longrightarrow\cW_0.
\end{equation}
It fixes all object labels and bar letters. On the coefficient
$x:(\rho\bG)\bP\to\bQ\bF$ take the class of
\[
  S(\bG)B_{\bn}S(\bP)
    \xrightarrow{s_{\bG}\,S(\bP)}
             B_{\bm}S((\rho\bG)\bP)
    \xrightarrow{B_{\bm} S(x)} B_{\bm}S(\bQ) S(\bF).
\]
The notation $S(x)$ extends linearly from elementary tensors.
Naturality in Lemma~\ref{slides} is exactly the assertion for
the two end faces of each bar. For composition, slide the inner
intervening matching first and then the outer one. The resulting
map agrees with sliding their stack by \eqref{stack} and planar
interchange with $S(x)$. This gives equality term by term
on the grid paths in \eqref{paste}, with identical signs.
To see bijectivity on coefficients, both
precomposition by the slide and postcomposition of the
diagrams by the invertible braid are isomorphisms on
homotopy classes. The remaining map is
\[
 \bigotimes_a\Hom(G_{\rho(a)}P_a,Q_aF_a)
 \longrightarrow
 \Hom\big(S((\rho\bG)\bP),S(\bQ\bF)\big).
\]
It is an isomorphism by bending. In the bent closure every
circle belongs to a single slot, and the tensor product of
the dotted disk bases goes to the dotted disk basis. This
argument allows nonalternating signs between different slots.
All these equalities take place in the coefficient $H^0W$.
No chain representative of a slide is chosen in \eqref{entry}.

\subsection*{Leaving on actual complexes}
On the other side of \eqref{span} there is a dg functor
\begin{equation}\label{exit}
               \cW\longrightarrow\ch(A),\qquad
                   \bP\longmapsto\Cl(U_P).
\end{equation}
Here $\Cl$ means close the planar web around the center of an
annulus, then evaluate in the plane by maps from the empty web.
Use this termwise on complexes. Cyclic rotation on these closures
is strict up to the canonical planar identifications. For example,
place the successive factors in angular intervals. Rotation acts
on the closed web and on a filling foam by the same change of
angular coordinates. Moving an interval in two steps or in one
gives the same identification by planar reparametrization. A
full rotation acts as the identity. The convention on complexes
is the usual signed cyclic interchange.

Send all positive total bar lengths to zero. On length zero,
put $D=S(\bF)$ and let $x:D U_P\to U_Q D$. The map of
complexes of morphisms is the contraction
\begin{equation}\label{closure}
\begin{split}
 \Cl(U_P)&\xrightarrow{\eta_D}\Cl(D^R D U_P)
       \xrightarrow{D^R x}\Cl(D^R U_Q D)\\
 &\xrightarrow{\rm rotate}\Cl(D D^R U_Q)
                      \xrightarrow{\epsilon_D}\Cl(U_Q).
\end{split}
\end{equation}
It has the height and weight of $x$. We check in particular
why there is no higher coherence condition at this step.
For $a:D\to D'$ and $x:D'U_P\to U_Q D$ the two terms to be
compared are the contractions of $(U_Qa)x$ and $x(aU_P)$.
Write $a^R:D'^R\to D^R$ for
the mate. One may use unshifted adjoints in these formulas,
since the unit and counit shifts cancel. Move $a$ through
the counit by
$\epsilon_{D'}(aD'^R)=\epsilon_D(Da^R)$, then around the
closure and through the unit by
$(a^R D')\eta_{D'}=(D^R a)\eta_D$.
The two contractions are equal as chain-level maps. This kills every length-one
boundary, and the assertion for greater lengths is automatic.
For two successive length-zero arrows the unit of the composite
is obtained by inserting the second unit inside the first,
and the counit removes the two in reverse nesting order.
Rotating the two rows together or one at a time therefore gives
the same composite. All the moving rows have height zero. These
calculations prove \eqref{exit}, including the commutator
differential on the coefficient. We have used only strict planar
matchings in the contraction.

\subsection*{The resulting placement}
Composing the right map of \eqref{span}, the inverse of
\eqref{entry} and the contraction \eqref{contract} gives the
left arrow below. The right arrow restricts \eqref{exit}
along the left map of \eqref{span}.
\begin{equation}\label{zigzag}
 \bigotimes_{c\in\operatorname{cyc}(\rho)}\raw_{d_c}
         \ \xleftarrow[\sim]{\ \Psi\ }\ \wk_\beta\
         \xrightarrow{\ \mathcal E\ }\ \ch(A).
\end{equation}
Only now do we take perfect hulls. On finite twisted
complexes $\Psi$ is still quasi-fully faithful, by the
filtrations of the mapping complexes. Its essential image in
the homotopy category contains the original objects up to
isomorphism and is closed under shifts and cones by fullness.
It therefore gives an equivalence, which extends to idempotent
completions. The values of $\mathcal E$ are perfect, since the
closed webs have finite free evaluations by the disk calculus.
To see separate exactness, take the external tensor product of
finite twisted complexes in the raw tensor category. The
differential is the sum of the input matrices with Koszul
signs. This construction commutes with cones in each variable,
and idempotents act by their tensor product. Composing with
the inverse equivalence and $\mathcal E$ gives $\Phi$.

For the comparison with the usual complex it is helpful to
avoid abstract inverses altogether. Put each given disk box
at a single position of its cycle and identities elsewhere.
On an arrow of boxes the intervening rows are identities.
Its image under \eqref{entry} is represented by the genuine
cycle $1_{B_{\bn}} S(x)$ in the coefficient of length zero.
These cycles give a strict lift through $\wk_\beta$ on the
whole subcategory of disk maps. In particular the differential
matrices of complexes of boxes lift with their actual composites.
After \eqref{exit} the answer is the usual total complex of
the braid with the given boxes inserted. This argument applies
also to a marked dot and to the comparison of a disk bracket
with a bounded model on matchings.

At either specialization the diagram \eqref{zigzag} and this
strict lift commute with tensoring. For $\Psi$ use the same Yoneda
contractions, the same disk bases in \eqref{entry}, and
Lemma~\ref{truncation}. Applying base change to a lift over $A$
therefore gives a lift of the specialized object or arrow.
Inverting the specialized equivalence identifies it with
any other such lift, compatibly on morphisms.
The diagram in that fiber can also act on idempotents and
arrows that exist only there, in particular the left inverses
in Lemma~\ref{split}. The color of an actual component is selected
by its dot idempotent as in \cite[Appendix B, (60)]{RW}.
This proves Proposition~\ref{hyp} and completes the proof of
Theorem~\ref{main}. \hfill$\square$

\section{The kernel and the whole Lee filtration}\label{whole}

We now prove Theorem~\ref{all}. For Theorem~\ref{main} it was
enough to distinguish words with different count vectors.
To control arbitrary sums it is necessary to compare the
relations \emph{within} each count vector. For example the
two balanced words at width two have the same count, and
their images under the projection will be proportional.
We will show that the same relation holds after capping.

\subsection*{The last possible height of a count}

For a packet $P_u$ put $h_a=(d^2-a^2)/2$ as in the test
placement. The unfiltered Lee category has one block for each
count $a$. At winding $d$ its simple is represented by any
colored power with this count. An unknotted placement takes the
unshifted simple to a line in height zero. By counting words,
$E_v$ has multiplicity $\binom{v}{(v-a)/2}$ at $a$ (zero
outside the admissible range). Equation~\eqref{tldec} gives
multiplicity one for $S_v$ at each $a=-v,-v+2,\ldots,v$.
For example the multiplicities on the right telescope to the
binomial coefficient just given, and the change of basis is
triangular.

Thus any factor with this count has $v\ge|a|$ and contributes at
\begin{equation}\label{tops}
          h_a-\tfrac12(v^2-a^2)-D\ \le\ h_a .
\end{equation}
At equality $v=|a|$ and $D=0$. We need a refinement of the turn
calculation only at this equality.

\begin{lem}\label{saturated}
In the resolution list in Lemma~\ref{tower} before sorting,
every factor with $D=0$ has $e\ge0$. For each terminal width $v$
of the proper parity there is exactly one factor $S_v$ with
$D=e=0$.
\end{lem}
\begin{proof}
All height inequalities must be equalities, including the last
one when the remaining power is split into simples. In particular
its highest simple must be used. At width $k$ a turn must take
place in the last row of a full twist, by the strict inequality in the proof of Lemma~\ref{tower}. If the letter is $\sigma_i$
with $1\le i\le k-1$, the smaller width is $k-2$ by
\cite[Lemma~A.3(3)]{RW}. By equality in the crossing bound,
$\omega=2k-3$ and the crossing count of the turned diagram is
$L=(k-1)^2+i-1$. Write $L'$ for the length of the smaller
positive word. Changing from the raw to the normalized classical
grading of the turned diagram adds $L-3\omega$ in quantum
degree and subtracts $\omega$ in height. Comparing to the
smaller positive diagram, the resulting increment of $q-p$
in the raw shifts is
\[
                          L'-L+2\omega
\]
plus any split disk label. The turn itself adds $(1,1)$.

For $i<k-1$, the smaller word consists of $k-3$ complete
rows and $i-1$ letters on $k-2$ strands, with a completed
row allowed. Thus $L'=(k-3)^2+i-1$ and $L-L'=4k-8$ and the increment is two.
For $i=k-1$ the smaller word is the full twist on $k-2$
strands with a split disk. Now $L-L'=4k-7$ and the increment
is zero or two. At $k=2$ this is the direct calculation
$L=1,L'=0,\omega=1$. For the flipped presentations read the
row from the other end. Therefore zero total increment forces
the very last letter at every turn, always with the lower
disk label, followed by through choices once width $v$ is
reached. Conversely, at the very last letter there are
no further discarded crossings. The mixed-pair count in
Lemma~\ref{tower} is then an equality. Thus this path achieves
$D=e=0$. It is unique and the highest simple has multiplicity
one.
\end{proof}

It follows from \eqref{tops} that at count $a$ the retained
object has at most one line in height $h_a$ and nothing above
it. Swaps preserve the list and cancellations only shorten it.
The torus test forces that line to survive. Therefore $\pi_u$ at
$1$ has rank exactly one on the words of each count. For several
packets, the tensor product and the left inverses of
Lemma~\ref{split} give one line of image per vector of counts
in any exterior without additional components. This is an
image calculation. There can be
additional homology in the target in lower heights of a given
block.

\subsection*{Killing the undotted births}

For any degree-$(0,0)$ annular morphism $I:P_{u-2}\to P_u$,
\begin{equation}\label{kill}
                         (\pi_u I)_1=0 .
\end{equation}
Indeed sort the source list at $e=-2$, using exactly the
operation of Lemma~\ref{tower} with a different cut. The
subobject with $e>-2$ has shifts in $\delta$ strictly below
$u$, while every factor of the target $P_u\quotp$ has shift at
least $u$. A bidegree-$(0,0)$ arrow between these factors would have
negative underlying $\delta$. By \eqref{diag} and exactness the
composite factors through $P_{u-2}^{\le-2}$. At count $a$ and
height $h_a$ this latter object has zero Lee homology by
\eqref{tops} and Lemma~\ref{saturated} at width $u-2$.
The source in each count is a sum of shifted simples
concentrated at its own $h_a$, as seen by the unknotted placement, proving
\eqref{kill} in the annular category.

\begin{lem}\label{birth}
In the placed diagram the joint projection on Lee homology
kills the image of the undotted annulus creating two adjacent
copies in a packet with opposite reference directions.
\end{lem}
\begin{proof}
We first construct the annular arrow and then compute its
placement. Both steps are needed because the intervening
row for this arrow is a cup. Take alternating reference directions. Let $F$
be the planar matching inserting an adjacent cup, and write
$\Theta_j$ for the cut framed twist on $j$ strands. Rotation of
the transverse disk through one full negative turn takes the
cup along with the old points. Moving the cup through this
twist gives the framed tangle comparison
\[
                       F\Theta_{u-2}\ \longrightarrow\ \Theta_u F.
\]
It includes the individual framing turns. Equivalently use
product coordinates before applying the disk rotation to the
whole tube. The two new strands have opposite reference signs,
so the total signed writhe change is zero. This is a height-
and weight-zero chain map up to homotopy. Use it as the
length-zero coefficient in \eqref{simplebar} with intervening
row $F$. This gives $I$.

Here are details of the placement comparison for this arrow,
which has a nonidentity intervening row. In \eqref{contract}
use $F$ at \emph{every} position of the selected cycle, identity
rows elsewhere, and put the twist comparison in one slot of
the cycle. The other slot coefficients are identities. Pasting
gives the asserted $I$. In \eqref{entry} choose a chain
representative of the single open slide $s_{\bF}$. Stack it with
the input boxes, then apply the tuple of coefficient maps with
the output braid held fixed. This gives an actual closed
degree-zero matrix in $\wk_\beta$. Indeed with respect
to the disk-box complexes each entry is a degree-zero cycle
in the open-braid coefficient, and the matrix commutes with
the box differentials by planar interchange and the disk
chain-map equation. Its projection gives exactly the prescribed
matrix in $\cW_0$. No simultaneous choice of chain representatives
for products of slides is required.

Under \eqref{closure} this movie wraps the cup around the
selected ribbon. To describe its surface, cut the ribbon at
the marked positions. The unit creates one small disk at each
cut. The slide carries the joining arcs through the open
strands. The counit adds one band from the disk at position
$a$ to that at $\rho(a)$. Their incidence graph is a single
cycle. The new surface is connected, oriented, has Euler
characteristic zero and has exactly the two new boundary
circles. Thus it is an annulus. The other strands give
cylinders to their respective outputs. The unit and counit
are the birth and saddle, so there are no dots. The full twist
includes the framing turns and transports the interval between
the new points with the ribbon.

The disk comparisons used here are the ones for the
actual oriented tangle movie, transported to matching models
and back. In particular no choice of generators of the Lee
lines has been made in identifying the surface. The framing
extends componentwise. On an old cylinder the two end framings
agree. On the annulus the boundary writhe in the induced
orientation is $f_i+f_i-2f_i=0$, the vanishing of its relative
normal Euler number. Thus the surface can be used as a framed
cobordism.

At this step we only need the Lee map. By the cobordism
formula \cite[Prop.~2.8(5)]{RW} it depends, up to a common
nonzero scalar, only on orientation extensions and the Euler
characteristics and boundary counts of the components. The
map is therefore that of the standard parallelism annulus in
the surgery framing. No uniqueness assertion for the embedding
of the wrapped annulus is needed. This proves that \eqref{kill}
kills the Lee image of the standard birth after placement.
\end{proof}

\begin{prop}\label{kernel}
For the alternating cable in any fixed exterior, with no
additional boundary link, the kernel of the joint projection
on unfiltered Lee homology is spanned by the images of
undotted adjacent annular births in the surgery framings.
\end{prop}
\begin{proof}
Such a birth on an old orientation word gives a linear
combination of the two extensions by an opposite pair.
Both coefficients are nonzero, by \cite[Prop.~2.8(5)]{RW}.
Modulo the birth images, words interchanged at adjacent unequal
directions are therefore proportional. Such interchanges
connect all words of given counts. The quotient has dimension
at most one per count vector. By Lemma~\ref{birth} the projection
factors through it, and by Lemma~\ref{split} the images of
one word per count vector are independent. This proves the
claim without having to choose signs for a permutation action.
\end{proof}

\subsection*{Passing to fillings}
\begin{proof}[Proof of Theorem~\ref{all}]
Start with the Legendrian surgery trace. Work first in a total
class $\dd$ with entries $0,1$. The widths at each stage are
$\dd+2\mathbf r$, and we may order the reference strands
alternately, using this order in the identification of the
parallel cores with the input link. The cable-to-filling map
kills every birth of Proposition~\ref{kernel}. After capping
by the two parallel cores the annulus becomes a sphere bounding
the product of the core disk with the intervening interval,
disjoint from all other cores. A small neighborhood of this product
is a ball in which the undotted sphere evaluates to zero. Thus a vector with
nonzero image in the filling module must have nonzero image
under the joint projection. Its degree satisfies $h+w-N\ge0$
by \eqref{cancellation} and the contact calculation.

The filtered presentation \cite[(15), (28)]{RW} implies the
same bound in the module. Explicitly, below this bound every
single stage vector maps to zero, hence so does any sum of
such representatives. In fact the two kernels coincide.
An individual word maps under core capping to a nonzero
multiple of the canonical generator with sum $\dd$ and
difference its count vector, by \cite[Thm.~4.9]{RW}.
Distinct count vectors give independent classes. At a fixed height the shift of the
filtration in this presentation is $-N$. For an arbitrary
total class use \cite[(16)]{RW} to change the class to its
$0,1$ parity representative. If $\alpha$ is replaced by
$\dd$ the shifts are
$((\alpha^2-\dd^2)/2,(\dd^2-\alpha^2)/2)$, so $h+q$
is unchanged. This use of (16) is only
for a trace with no one-handles.

For a Stein domain with one-handles the enlargement $X\subset Y$
of Section~\ref{consequences} induces an injection on Lee
lasagna modules. Indeed the map takes canonical double classes
to their images under the injection on $H_2$, by
\cite[Thms.~4.1, 4.9]{RW}. It preserves height and is filtered
of degree zero. The bound therefore pulls back.

Finally take a contact-framed Legendrian boundary link and the
capping map of Corollary~\ref{legend}. Each disk reaches the
incoming link, so the Lee gluing formula sends each double
class to a nonzero multiple of a single capped double class.
This assignment is injective. The relative handle coordinates
of the two parts recover which components were assigned to
each part. For a fixed partition, differences are absolute
classes, which inject because the added handles have index
two. The cap is of filtration degree zero by the computation
in Corollary~\ref{legend}, and has height zero as the capping
disks are disjoint. The bound again pulls back.
\end{proof}

\subsection*{A second proof using stabilization}
For Theorem~\ref{all} alone one can avoid identifying the
placed movie in Lemma~\ref{birth}. We give this variant to
clarify the role of the filtration in the argument. It uses
the disk arrow $I$ of that lemma and \eqref{kill}, but makes
no comparison of two cobordism maps in a general exterior.

For a fixed signed count vector $\bb$, let
$\lambda_{\uu}(\bb)$ be the degree of a single word as in
\eqref{value}, with the empty value set to zero. As the widths
increase by pairs these integers are nonincreasing by
\cite[Prop.~5.4 and its proof]{RW}. In the Stein case they
are bounded below by Proposition~\ref{support}. Hence they
attain their minimum and are constant as soon as each width exceeds a suitable threshold.

Fix an adjacent pair in packet $i$. At the smaller width
$\uu-2\mathbf e_i$ choose an old word with counts $\bb$.
At width $\uu$ let $V$ be the plane spanned by its two
extensions with an opposite pair in those positions. Both
of the following maps send the old word to a nonzero
vector in $V$.
\begin{enumerate}
\item The geometric birth of an undotted annulus
has this property by the Lee formula \cite[Prop.~2.8(5)]{RW}.
\item The placement of the abstract arrow $I$ also has this
property. To see it, split the open twists at $1$ by the
old endpoint colors. A compatible cup has equal colors on
its two ends, giving precisely the two opposite pairs in
absolute directions. The disk isomorphism
$F\Theta_{u-2}\simeq\Theta_uF$ transports the colors along
each arc. On each compatible summand replace the two colored
pure twists by the shifted identities of Lemma~\ref{split}.
The shifts are the same because the count is unchanged.
The isomorphism is now a nonzero scalar on the colored
matching $F$. Its length-zero trace class is nonzero, since
a primitive matrix idempotent has trace one. It gives an
isomorphism of the corresponding annular simples. Placement
preserves this isomorphism, and the placed source is the
old orientation line.
\end{enumerate}

Both maps have degree zero before the width correction. Their
images thus have $\lambda$ at most
$\lambda_{\uu-2\mathbf e_i}(\bb)-2$. When both widths are
in the constant range this is strictly less than
$\lambda_{\uu}(\bb)$. The subspace of $V$ strictly below $\lambda_{\uu}(\bb)$
has dimension at most one, since neither individual extension
is in it. The two images are therefore proportional. By
\eqref{kill} the projection kills the actual annular birth in
this range.

Return to a parity representative $\dd$ of the total class,
as in the first proof. For a given finite sum of cable
representatives there are only
finitely many count vectors in their orientation expansions.
Increase widths to a common stage at which all these counts
are constant, also at every immediate predecessor. This can
be done by adding dotted annuli at the ends of the packets
without averaging. Capping the two extra cores gives a
once-dotted sphere, hence the same filling. These operations
do not raise the normalized degree or introduce new count
vectors. The adjacent interchange proof of
Proposition~\ref{kernel} now applies on the direct sum of the
indicated count spaces at this one stage. A sum below the
bound maps to zero under the projection by the support of
its target, and hence to zero after capping. This gives the
trace estimate in Theorem~\ref{all}. The reductions for other
total classes, one-handles and boundary links are unchanged.

\section{Applications to tori and a Stein nucleus}\label{nuc}

\subsection*{Explicit ordinary classes in fixed tridegrees}
The following consequence does not require that the torus
be a fiber of a fibration.

\begin{cor}\label{infinite}
Suppose a compact connected Stein domain $X$ contains an embedded
oriented torus $T_0$ of square zero with class $F\ne0$.
For every $\ell\in\Z$ one has
\[
   \dim_{\Q}\cS^2_{0,0,0}(X;\ell F;\Q)
      =\dim_{\Q}\cS^2_{0,0,2}(X;\ell F;\Q)=\infty.
\]
The last two subscripts are height and quantum degree.
For $k>|\ell|$ take $k$ positive and $k-\ell$ negative
parallel copies of $T_0$. These fillings are independent.
So are the fillings with one dot on a single positive copy.
\end{cor}
\begin{proof}
The fillings are analogous to the parallel tori in \cite{E}.
Here we can use the nonzero two-class $F$ to detect them.
By enlarging $X$ as in Section~\ref{consequences} we can
suppose it is a Stein trace. Indeed $F$ stays nonzero and a
relation between the indicated fillings would persist under
inclusion. The torus has trivial normal bundle. Use a product
framing and take distinct points in a normal disk for the
parallel copies.

Fix $\epsilon=0,1$ dots as in the statement. First interpret
the fillings in Lee theory. On each torus split $1$ as the
sum of the two dot idempotents. On the dotted component use
their difference instead. By \cite[Rem.~4.5, Def.~4.7]{RW}
each choice gives a nonzero multiple of the double-class
generator for the corresponding partition. The coordinate
\[
                           (kF,(\ell-k)F)
\]
is attained exactly once, by putting all the positive copies
in the first part and all the negative ones in the second.
It does not occur for any smaller $k$, since $F$ has infinite
order. Looking at the largest index in any finite sum proves
independence in Lee theory.

Each surface has height zero, cost $2\epsilon$ and quantum
residue $2\epsilon$ modulo four. Thus every nonzero combination
for this fixed $\epsilon$ has filtration degree exactly
$2\epsilon$ by Theorem~\ref{all}. In particular these specific
fillings are independent in the associated graded.

The claim about the stated ordinary fillings now follows
from Lemma~\ref{ordinary} applied to every finite subfamily.
\end{proof}

For the torus in Corollary~\ref{infinite} we also have
\[
                       s(X;kF)=2\qquad (k\ne0).
\]
Indeed a connected $a$-sheeted cover of $T_0$ embeds in its
normal disk bundle for any $a>0$. Choose a map
$g:T_0\to S^1$ representing a primitive integral cohomology
class and use the equation $z^a=cg$ in a normal complex
coordinate, with $c>0$ small. The covering is connected by
primitivity and is itself a torus. Reversing orientation if
necessary gives the upper bound by \cite[Cor.~4.16]{RW}.
The lower bound is Theorem~\ref{main}.

\subsection*{A calculation at every width}
Consider the Gompf nucleus $N(2)$ given by the
$0$-framed right trefoil and its $-2$-framed meridian. The right trefoil can be drawn as
the Legendrian rainbow closure of the positive two-braid
$\sigma_1^3$, and a small two-cusped Legendrian meridian
encircles one straight segment. This gives the required
simultaneous Thurston--Bennequin numbers $1$ and $-1$.
Capping a punctured torus for the trefoil by the zero-framed
core gives a torus of square zero in the first handle class
$F$. In particular $s(N(2);kF)=2$ for $k\ne0$.
Write $C_{n,m}$ for the surgery
cable, with $n$ odd and $m$ even and reference counts $(1,0)$.
Use $Q=w-n-m$. The reference writhe is zero, so $Q=-j-n-m$
in the classical mirror convention.

\begin{cor}\label{maxrank}
In height zero at every such pair of widths,
\[
 \dim_{\Q}\gr_Q^2\KhR^0_{\Lee}(C_{n,m})=\frac{n+1}{2},
 \qquad \gr_Q^j\KhR^0_{\Lee}(C_{n,m})=0\quad (j>2).
\]
One orientation for each positive odd trefoil count and
balanced meridians gives a basis of the degree-two quotient.
\end{cor}
\begin{proof}
With
$M=\left(\begin{smallmatrix}0&1\\1&-2\end{smallmatrix}\right)$,
a height-zero count $(a,b)$ satisfies $b(a-b)=0$. Since $a$
is odd and $b$ even, $b=0$. Select one word for each positive
odd $a\le n$ and also its global reverse, reversing all the
meridians as well. By Proposition~\ref{support}, every nonzero
vector in this $(n+1)$-dimensional span has $Q\ge0$.

For the upper bound take a once-punctured torus spanning the
trefoil in the ball. In its trivial normal disk bundle take a
connected $a$-sheeted multisection for $a>0$. Explicitly, choose
a circle-valued function $g$ representing a primitive integral
class and constant near the boundary. The equation $z^a=cg$
for small $c>0$ has the required monodromy and gives $a$
zero-framed parallels. The surface has Euler characteristic
$-a$. Add the remaining opposite pairs by disjoint annuli
in the collar, one for each pair. The annuli can be taken
over disjoint short intervals in each packet after ordering
the strands. A braid of the parallel points in the collar
allows any prescribed ordering.

On each connected component the undotted and once-dotted
maps give two independent combinations of the two orientation
extensions, since the dot has eigenvalues $1,-1$. Hence every
individual generator is a combination of these surface images.
The largest cost is
\[
            a+2+2\big((n-a)/2+m/2\big)=n+m+2 .
\]
This computation can use the orientations extending the
surfaces as reference. All reference choices of counts
$(\pm a,0)$ have writhe zero, so the identification in
\cite[(10), Rem.~B.3]{RW} preserves the filtration and
the individual orientation lines. The construction is framed. The vertical tangent plane of the disk bundle
identifies with the normal bundle of the multisection by
transversality. It gives the zero framing on each boundary
component because $g$ is constant there, and each parallelism
annulus carries its opposite pair in the given framing.

In the top quotient, an undotted adjacent birth identifies
the two words interchanged at an opposite pair up to units.
Indeed the source word on two fewer strands has cost at most
$n+m$ by the same construction. The undotted multisection
with all choices of annular decorations has cost at most
$n+m$ too. By isolating the choices on the annuli this
identifies the two signs of the coherent part up to units.
Thus at most one generator per positive $a$ remains.
For the reverse inequality, in each selected pair of globally
reversed words take the combination of residue two for $Q$.
These combinations are independent. Every nonzero linear
combination of them has $0\le Q\le2$ and $Q\equiv2\bmod4$,
hence has degree exactly two. This proves the assertion.
\end{proof}

\end{document}